\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={High-Dimensional Drums of Any Shape Obey Pólya's (1954) Conjecture at Every Tone up to a Superexponential Rank},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[P\'olya's conjecture for the first eigenvalues in high dimension]{High-Dimensional Drums of Any Shape Obey P\'olya's (1954) Conjecture at Every Tone up to a Superexponential Rank}
\author{Dave Goel}

\newcommand{\Rd}{\mathbb R^d}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25653674}{December 26, 2026, 10:35 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/LTHJV.NZZDV}{mathpreprints.org/LTHJV.NZZDV}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
P\'olya conjectured in 1954 that every Dirichlet eigenvalue of a domain in $\mathbb R^d$ is at least the value that Weyl's law predicts from its rank and the volume of the domain.
We prove this with strict inequality for every open set of finite positive volume and every rank up to $(1.825\sqrt d)^d$, when $d$ exceeds a threshold independent of the set.
The proof uses operator-valued Lieb--Thirring inequalities and monotonicity of normalized Riesz means to reduce the count to heat traces on random sections, and samples a Brownian bridge at finitely many times.
For $1\le p<d$, move a uniformly random point of $U$ by finitely many centered jointly Gaussian displacements in a uniformly random $p$-plane, with covariance blocks $Q_{ij}I_p$ in orthonormal coordinates, where plane and displacements are chosen independently of the point.
The probability that all moved points lie in $U$ is at most that for the equal-volume ball, for every open $U$ of finite positive volume, if and only if $\operatorname{rank}Q\le d$.
In large dimensions, combining the general bound with Neumann cuts in four directions gives the range $(cd)^d$ for bounded convex domains, with an absolute constant $c>0$, and $(c\sqrt{dm})^d$ for bounded open sets whose parallel sections of dimension $1\le m<d$ are convex or empty almost everywhere.
We also study the infimum of the volumes of open sets with at least $j$ eigenvalues not exceeding one.
P\'olya's conjecture bounds it below by $(2\pi)^d j/\omega_d$, where $\omega_d$ is the volume of the unit ball.
In every dimension $d\ge2$ we prove that it increases from $j$ to $j+1$ by at least $c_d j^{-(d-1)/2}$, where $c_d>0$ depends only on $d$.
Hence at fixed volume the infimum of the $(j+1)$st eigenvalue is strictly larger than that of the $j$th.
We assume neither existence nor regularity of optimal sets.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/LTHJV.NZZDV}{mathpreprints.org/LTHJV.NZZDV} and \href{https://github.com/david44hello/paper_polya_initial_ranks_high_dimension/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-26, 10:35 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25653674}{doi:10.5281/zenodo.25653674} (latest \href{https://doi.org/10.5281/zenodo.25653673}{25653673}) \textperiodcentered{} \href{https://github.com/david44hello/paper_polya_initial_ranks_high_dimension/tree/v1}{GitHub v1}
\item \textbf{2026-12-27, 06:50 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25677791}{doi:10.5281/zenodo.25677791} \textperiodcentered{} \href{https://github.com/david44hello/paper_polya_initial_ranks_high_dimension/tree/v2}{GitHub v2}
\item \textbf{2026-12-27, 13:45 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25688167}{doi:10.5281/zenodo.25688167} \textperiodcentered{} \href{https://github.com/david44hello/paper_polya_initial_ranks_high_dimension/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright\urlstyle{same}\mathchardef\UrlBigBreakPenalty=10000 Lean source link (when available):\\\url{https://github.com/david44hello/paper_polya_initial_ranks_high_dimension/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}

\paragraph{Main results.}
How small can an open set be if $j$ of its Dirichlet eigenvalues are at most one?
For $d\ge2$ and $j\ge1$ let $m_j$ be the infimum of the volumes of the open sets in $\mathbb R^d$ of finite volume that have at least $j$ Dirichlet eigenvalues not exceeding one, counted with multiplicity.
By scaling, $m_j^{2/d}$ is the infimum of the $j$th eigenvalue over the open sets of volume one.
P\'olya \cite{Polya} conjectured in 1954 that the number of eigenvalues up to any energy is at most the leading term of Weyl's law.
For all open sets of finite positive volume in $\mathbb R^d$ together, this is equivalent to
\[
 m_j\ge\frac{j}{L_{0,d}}\quad(j\ge1),\qquad L_{0,d}=(2\pi)^{-d}\omega_d ,
\]
where $\omega_d$ is the volume of the unit ball. By the work of Berezin \cite{Berezin} and of Li and Yau \cite{LY}, the bound holds for all $d$ and $j$ with the extra factor $(d/(d+2))^{d/2}$ on the right. Colbois and El Soufi \cite[Corollary~2.2]{CES} show that the conjecture is equivalent to a statement about the limit of $m_j/j$. We prove two results about the numbers $m_j$.

\smallskip
\noindent\textit{I. The first ranks in high dimension.}
If $d$ is sufficiently large, the bound holds for every $j\le(1.825\sqrt d)^d$. Moreover, the $j$th Dirichlet eigenvalue $\lambda_j(U)$ of every open set $U$ of finite positive volume satisfies $\lambda_j(U)>4\pi^2(j/(\omega_d|U|))^{2/d}$ for these $j$ (Theorem~\ref{th:ranks}). For bounded convex sets the range is $(cd)^d$ with an absolute constant $c>0$ (Theorem~\ref{th:convex}). For bounded open sets almost all of whose parallel sections of dimension $m$ are convex or empty it is $(c\sqrt{dm})^d$ (Theorem~\ref{th:parallel}).

\smallskip
\noindent\textit{II. The step from one rank to the next.}
In every dimension $d\ge2$ there is a constant $c_d>0$ such that, for every $j\ge1$,
\[
 c_d\,j^{-(d-1)/2}\le m_{j+1}-m_j\le m_1
\]
(Theorem~\ref{M:th:gap}). The upper bound is due to Colbois and El Soufi \cite[Corollary~2.1]{CES}. The lower bound says that one more eigenvalue always needs more volume, by at least a fixed multiple of $j^{-(d-1)/2}$. In particular, if an open set of volume one minimizes the $j$th eigenvalue, then its $(j+1)$st eigenvalue, counted with multiplicity, is strictly larger than its $j$th.

\smallskip
The first result bounds the numbers $m_j$ from below, at the first ranks and in sufficiently high dimension. The second bounds their increments, at every rank and in every dimension from two up. Added up, these lower bounds on the increments show only that $m_j$ grows at least like $\sqrt j$ for $d=2$ and like $\log j$ for $d=3$, and for $d\ge4$ their sum stays bounded. So they do not give P\'olya's conjecture, which remains open at unrestricted rank. The two proofs are independent of each other. Sections~\ref{sec:lift} to~\ref{sec:parallel} contain the first and Sections~\ref{M:sec:gaps} to~\ref{M:sec:saving} the second. The letters $p$, $h$, $H$, $Q$ and $C_d$ have separate meanings in the two groups of sections. The letter $m$ without an index is the dimension of a section and is unrelated to $m_j$.

\paragraph{The first ranks.}
Let $U$ be an open set of finite positive volume $|U|$ in $\mathbb R^d$, $d\ge2$.
Write $\lambda_n(U)$ for the Dirichlet eigenvalues of $-\Delta$,
ordered nondecreasingly with multiplicity, starting at $n=1$.
The form domain is $H^1_0(U)$. Put
$N_U(E)=\#\{n:\lambda_n(U)\le E\}$ for $E>0$, and let $\omega_d$
be the volume of the unit ball. In this notation P\'olya's conjecture says that
$N_U(E)\le (2\pi)^{-d}\omega_d |U| E^{d/2}$ always holds. This is known for domains
that tile space and for balls in every dimension (see \cite{FLPS}).

\begin{theorem}\label{th:ranks}
For every sufficiently large integer $d$, every such $U$ satisfies
\[
 \lambda_n(U)>4\pi^2\left(\frac{n}{\omega_d|U|}\right)^{2/d}
       \qquad\big(1\le n\le (1.825\sqrt d)^d,\quad n\in\mathbb N\big).
\]
\end{theorem}

There are no boundary regularity, convexity or connectedness assumptions.
The dimension threshold is qualitative. The theorem concerns an initial
segment in each sufficiently large dimension and leaves the question
at unrestricted index open. Freitas \cite{Freitas} obtained an
exponentially growing range using Faber--Krahn. Here the logarithm of
the number of indices is $\frac12 d\log d+O(d)$.

For bounded convex domains Theorem~\ref{th:convex} gives a longer
range of $(cd)^d$ eigenvalues, with an absolute $c>0$. Its proof uses
Neumann cuts in four directions of small total projected area, so that
the leading count on the remaining coordinates involves a second-order
Riesz mean. Section~\ref{sec:convex} can be read directly after the
normalized heat comparison \eqref{eq:gamma}. In Theorem~\ref{th:parallel}
we obtain a range of $(c\sqrt{dm})^d$ indices when almost all parallel
sections in a fixed $m$-dimensional subspace are convex or empty.
In particular the $(cd)^d$ range holds for convex hyperplane sections
with no restriction on their variation. The proof retains a directional
energy on short chords and compares heat traces at two positions.

For arbitrary domains we give three versions of the estimate. Each constant $b$ below stands for
the range $1\le n\le(b\sqrt d)^d$.
\begin{itemize}
\item The constant $1.825$ uses Peteranderl's sharp high-dimensional
operator-valued Lieb--Thirring theorem \cite{Peteranderl}.
\item Using instead the line bound of Read and Schulz \cite{RS}
and the lifting theorem of Laptev and Weidl \cite{LW} gives $1.610$.
\item Working directly with the order-two Riesz mean of the whole set
gives $1.423$. This version requires no estimates for operator-valued
potentials.
\end{itemize}
The first two arguments use random sections with codimension negligible
compared to $d$. The normalized Riesz mean is compared to the normalized
heat trace at a slightly shorter time than the main energy scale would
suggest. We then sample the return path at a fixed number of intermediate
times and compare with a ball. Theorem~\ref{th:rearrange} gives the exact
range for this comparison. The distinction between a fixed number of
observations and all times matters even for smooth convex sets.

Write $R=(|U|/\omega_d)^{1/d}$ for the volume radius. Our estimate is
uniform over $R\sqrt E\le d^{3/2}/a$ for each fixed $a>0$. The limiting
upper bound for the ratio to the Weyl term is $CH(a)$, where $C$ is
respectively $e$, $2e/\sqrt3$ or $e^2/2$ and $H$ is the bridge
probability factor computed below.

For a single fixed set, P\'olya's bound is known at high frequencies in many cases. Ivrii \cite{Ivrii} proved the two-term Weyl law for smooth bounded domains whose periodic billiard paths have measure zero, and P\'olya's bound follows above a frequency that depends on the domain. Peng and Wu \cite[Theorem~B]{PW} state the law without this condition. Perreault \cite{PerConvex,PerSmooth,PerStar,PerBeyond} proved P\'olya's bound at high frequencies for many smooth domains by a different method, without relying on a two-term Weyl law for the interior Dirichlet count. A companion paper \cite{Perim} proves it at high frequencies for every open set of finite positive volume and finite perimeter. In all these results the frequency threshold depends on the set. Theorem~\ref{th:ranks} concerns the opposite end of the spectrum. It starts at the first eigenvalue, and one dimension threshold serves all open sets of finite positive volume.

\section{From counts to heat traces on sections}\label{sec:lift}

Use the notation
\[
 L_{\gamma,m}=\frac{\Gamma(1+\gamma)}
    {(4\pi)^{m/2}\Gamma(1+\gamma+m/2)},\qquad
 R_\gamma(S,z)=\sum_j(z-\lambda_j(S))_+^\gamma\quad(\gamma>0)
\]
in dimension $m$, with $u_+=\max(u,0)$. Let $A_S$ be the Dirichlet
Laplacian on $S$. We first work on bounded open sets. Empty sets
contribute zero to every trace. Write $\operatorname{Tr}$ for the
operator trace and take $A_-=\max(-A,0)$ in the spectral calculus.
In particular $L_{0,d}=(2\pi)^{-d}\omega_d$.

\subsection{The order-one estimate}

For $k\ge1$ let $A_k^{\rm LT}$ be an admissible factor in the following
operator-valued Lieb--Thirring inequality on $\mathbb R^k$ with values
in an arbitrary separable Hilbert space:
\begin{equation}\label{eq:LT}
 \operatorname{Tr}(-\Delta\otimes I-V)_-
 \le A_k^{\rm LT} L_{1,k}\int_{\mathbb R^k}\operatorname{Tr}V(y)^{1+k/2}\,dy .
\end{equation}
Here $V$ is a bounded strongly measurable family of nonnegative
compact operators with bounded support and finite right side. We use
the following two choices.
\begin{enumerate}
\item For all sufficiently large $k$ one may take $A_k^{\rm LT}=1$
by \cite[Theorem~1(ii)]{Peteranderl}.
\item For every $k\ge1$ one may take $A_k^{\rm LT}=2/\sqrt3$ by
\cite[(2.1)]{RS} and \cite[Theorem~3.1]{LW}.
\end{enumerate}
For the second assertion we recall the lifting step, since we need
operator-valued potentials even in the final dimension. For $k=1$ the
coefficient is $4/(3\sqrt3\pi)$ by \cite[(2.1)]{RS}. When $k>1$ put
$y=(s,z)$ with $s$ scalar. Set
$W(s)=(-\Delta_z\otimes I-V(s,\cdot))_-$ and replace
$-\Delta_z\otimes I-V(s,\cdot)$ by $-W(s)$, lowering the form. The sharp operator-valued bound of
\cite[Theorem~3.1]{LW} gives
\[
 \int_{\mathbb R}\operatorname{Tr}W(s)^{3/2}\,ds
 \le L_{3/2,k-1}\int_{\mathbb R^k}\operatorname{Tr}V(y)^{1+k/2}\,dy.
\]
In particular $W(s)$ is compact for almost every $s$. Its strong
measurability follows by the resolvent expansion at a sufficiently
negative point and continuous functional calculus on a common
lower-bounded spectral interval. Indeed multiplication by $V(s,\cdot)$
on each fixed vector is measurable in $s$ by Fubini and separability.
Apply the line estimate to $W(s)$, and use
$L_{1,1}L_{3/2,k-1}=L_{1,k}$.

Let $p+k=d$, $p,k\ge1$. For a $p$-dimensional vector subspace $P$
and $y\in P^\perp$ put $S_y=\{x\in P:x+y\in U\}$. Set $q=1+k/2$.
For $T>0$ the sectional inequality is
\begin{equation}\label{eq:section}
 R_1(U,T)\le A_k^{\rm LT} L_{1,k}\int_{P^\perp} R_q(S_y,T)\,dy.
\end{equation}
Indeed use $V(y)=(T-A_{S_y})_+$ on $L^2(P)$, extended by zero
on the complement of the section. For every $u\in H^1_0(U)$,
extended by zero, almost every slice belongs to $H^1_0(S_y)$
by approximation with smooth compactly supported tests. Thus
\[
 \int_U(|\nabla u|^2-T|u|^2)
 \ge \int_{P^\perp}\big(\|\nabla_y u(\cdot,y)\|_2^2-
               \langle u(\cdot,y),V(y)u(\cdot,y)\rangle\big)\,dy .
\]
Use the variational principle followed by \eqref{eq:LT}. The potential
has norm at most $T$ and uniformly bounded rank by enclosure of all
sections in a fixed ball. For measurability enumerate rational boxes
in $P$ and take the union of those among the first $j$ whose closures
lie inside the section. Each test is open in $y$ by compactness.
The resolvents $(1+A)^{-1}$ of these finitely valued approximations,
extended by zero, converge strongly to the extended section resolvent
by the variational projection theorem. Indeed the increasing form spaces
contain every compactly supported smooth test eventually. Continuous
functional calculus with value zero at the zero resolvent eigenvalue
gives measurability of $V$. This argument applies in each fixed plane.

\subsection{A comparison using normalized Riesz means}

For a nonempty bounded open $S\subset\mathbb R^p$ put
\[
 M_q(S,z)=\frac{R_q(S,z)}{L_{q,p}|S|z^{q+p/2}},\qquad
 Z_S(t)=\frac{(4\pi t)^{p/2}}{|S|}\operatorname{Tr} e^{-t A_S}.
\]
For $q\ge2$, $M_q(S,z)$ is nondecreasing in $z>0$. This is the monotonicity of Harrell and Hermi
\cite[Theorem~2.1, (2.5)]{HH}. We derive it here from Yang's order-two inequality and the Riesz iteration formula. Write $X_{ij}=\int_S x u_i u_j$
for real orthonormal Dirichlet eigenfunctions, $g_{ij}=\lambda_j-\lambda_i$.
Then
\[
 \sum_j g_{ij}|X_{ij}|^2=p,\qquad
 \sum_j g_{ij}^2 |X_{ij}|^2=4\lambda_i .
\]
Indeed $x u_i$ has zero Dirichlet data in the form sense and
$(A_S-\lambda_i)(x u_i)=-2\nabla u_i$ weakly. Take its inner product
with $xu_i$ and also its squared norm. Multiply the first identity
by $(z-\lambda_i)_+^2$ and sum in $i$. Pairing the two orientations
for $\lambda_i,\lambda_j<z$ replaces the summands by
$(z-\lambda_i) g_{ij}^2 |X_{ij}|^2$ in their sum. For
$\lambda_i<z\le\lambda_j$ use $z-\lambda_i\le g_{ij}$. This proves
\[
 p R_2(S,z)\le4\sum_i\lambda_i(z-\lambda_i)_+,\qquad
 (p/2+2) R_2(S,z)\le z\,\partial_z R_2(S,z) .
\]
For $q>2$ integrate in energy against $(z-u)^{q-3}$ on $0<u<z$.
The beta integral expresses $M_q(S,z)$ as an average of $M_2(S,vz)$
with weight proportional to $v^{2+p/2}(1-v)^{q-3}$ on $(0,1)$.

For any $t>0$ the Laplace transform gives the exact identity
\[
 Z_S(t)=\int_0^\infty M_q(S,z)
      \frac{t^{q+p/2+1}z^{q+p/2}e^{-tz}}{\Gamma(q+p/2+1)}\,dz .
\]
This follows term by term by translating $z$ by each eigenvalue.
Consequently, writing $G_b$ for a gamma variable of shape $b$ and
rate one, we have
\begin{equation}\label{eq:gamma}
 M_q(S,T)\le\frac{Z_S(t)}{\mathbb P(G_{q+p/2+1}\ge tT)}
 \qquad(q\ge2).
\end{equation}

\subsection{The three ways to estimate the count}

Put $D=d/2$ and choose
\[
 t=(1-d^{-1/4})D/E .
\]
First take $2\le k<d$, $T=E(1+1/D)$. Since the count includes
equality, each eigenvalue at most $E$ contributes at least $E/D$
to $R_1(U,T)$. Combine this with \eqref{eq:section} and
\eqref{eq:gamma}. Using $L_{1,k}L_{q,p}=L_{1,d}$ and $q+p/2=D+1$,
we obtain
\begin{equation}\label{eq:heat}
 \frac{N_U(E)}{L_{0,d}|U|E^D}\le C_d
 \frac{(4\pi t)^{p/2}}{|U|}\int_{P^\perp}\operatorname{Tr} e^{-t A_{S_y}}\,dy,
 \qquad
 C_d=\frac{A_k^{\rm LT}(1+1/D)^D}{\mathbb P(G_{D+2}\ge tT)} .
\end{equation}
The probability tends to one as $d\to\infty$ by Chebyshev's
inequality, since the difference between the mean and $tT$ is
asymptotic to $d^{3/4}/2$ while the variance is $D+2$.
Thus with $k=\lfloor\sqrt d\rfloor$ and the first choice in
\eqref{eq:LT}, $C_d\to e$. With $k=2$ and the second choice,
$C_d\to 2e/\sqrt3$.

A third estimate does not use \eqref{eq:LT}. Set $p=d$, $k=0$,
$T=E(1+2/D)$ and use $N_U(E)\le(D/(2E))^2 R_2(U,T)$
and \eqref{eq:gamma}. Then \eqref{eq:heat} holds with the single
section $U$ and
\[
 C_d=\frac{D^2(1+2/D)^{D+2}}{2(D+1)(D+2)\mathbb P(G_{D+3}\ge tT)}
    \longrightarrow e^2/2 .
\]
All three estimates have $p/d\to1$. The small shortening of the heat
time in \eqref{eq:gamma} avoids a loss from pointwise comparison of
a high power with an exponential.

\section{Rearrangement at finitely many times}\label{sec:bridge}

For an integer $r\ge1$ and a real symmetric positive semidefinite
$r$ by $r$ matrix $Q$, let $J_{p,Q}(U)$ be the probability that
$x+Z_j\in U$ for all $1\le j\le r$, where $x$ is uniform on $U$,
$P$ is an independent rotation-invariant random $p$-plane, and
conditionally on $P$ the displacements $Z_j$ are centered jointly
Gaussian in $P$ with covariance $Q_{ij}I_p$ in orthonormal coordinates,
independent of $x$. The plane measure is probability. Let $B_R$ be the
equal-volume ball.

\begin{theorem}\label{th:rearrange}
For $1\le p<d$ the inequality $J_{p,Q}(U)\le J_{p,Q}(B_R)$ holds
for every open $U\subset\mathbb R^d$ of finite positive measure if
and only if $\operatorname{rank}Q\le d$. For $p=d$ the comparison
always holds.
\end{theorem}

\begin{proof}
If the rank is at most $d$, choose $a_j\in\mathbb R^d$ with
$a_i\cdot a_j=Q_{ij}$. Use $P$ also to denote orthogonal projection.
With $G$ an independent $d$ by $d$ matrix of independent standard real
normal entries, the displacements have the law of $PGa_j$. The key
identity is
\[
                       PG\ \overset{\rm law}= GP .
\]
Both laws are invariant under independent left and right orthogonal
transformations. They have identical singular value distributions
by transposition. To conclude, average any bounded continuous matrix
test function over left and right Haar rotations. The average depends
only on the singular values, by singular value decomposition.

After this replacement, condition on $P$. The integral is over $x$
and the independent columns of $G$, with factors $\mathbf1_U(x)$,
$\mathbf1_U(x+GPa_j)$ and the Gaussian densities, divided by $|U|$.
All arguments are scalar linear combinations of the integration vectors.
By the rearrangement inequality of Brascamp, Lieb and Luttinger
\cite[Theorem~3.4]{BLL}, each indicator can be replaced by that of
$B_R$ to give an upper bound. The Gaussian densities are unchanged.
Undo the conditioning and use the same matrix identity. For $p=d$
use independent $d$-dimensional Gaussian columns directly, as many as
the rank requires.

Conversely, suppose $p<d$ and $h=\operatorname{rank}Q>d$. Among the
displacements choose $h$ with nonsingular covariance. The others are
fixed linear combinations of these almost surely. Consider first the
covariance $sQ$ as $s\to\infty$. In plane coordinates the joint density
of the selected displacements, multiplied by $s^{ph/2}$, is uniformly
bounded above and tends on bounded sets to a positive constant.
On the unit ball the selected displacements all have norm at most two
when the event holds. Thus $s^{ph/2}J_{p,sQ}(B_1)$ stays bounded.

Take an ellipsoid with $p$ long semiaxes $L\ge1$
and $k=d-p$ short ones $b=L^{-p/k}$, so its volume is $|B_1|$.
For graphs of linear maps $A:\mathbb R^p\to\mathbb R^k$ with
$\|A\|<b/(4L)$, and offsets $y\in P^\perp$ with $|y|<b/4$, the
section contains every $y+(u,Au)$ with $|u|<L/4$.
The set of such planes has measure at least $c(b/L)^{pk}$ by the
smooth positive density in the graph chart. Restrict the initial
coordinate $u$ and the $h$ selected displacement coordinates
in the graph to balls of radius $c_Q L$, where $c_Q>0$ is small
enough that every translated graph coordinate, including the dependent
ones, has norm below $L/4$. The graph Jacobian is at least one.
For this ellipsoid the lower limit of the rescaled probability as
$s\to\infty$ is therefore at least
\[
 c (b/L)^{pk} b^k L^{p(h+1)}=c L^{p(h-d)}
\]
with $c>0$ independent of $L$. Choose $L$ and then $s$ large.
Rescale both domains by $s^{-1/2}$ to get a counterexample for $Q$.
\end{proof}

For $0<s_1<\cdots<s_r<1$ write $Q_{ij}=\min(s_i,s_j)-s_i s_j$.
Split the heat kernel on the diagonal at these relative times.
In the resulting integral bound each Dirichlet kernel from above
by the free heat kernel in $P$ at the corresponding time increment.
Dividing their product by the free diagonal $(4\pi t)^{-p/2}$ gives
the joint density of $\sqrt{2t}$ times a standard Brownian bridge
in $P$ at the chosen times, by conditioning independent Gaussian
increments to sum to zero. The positions in that integral must
remain in the section at the sampled times. Thus for each fixed
$P$ the normalized heat trace integral in \eqref{eq:heat} is at most
the conditional probability defining $J_{p,2tQ}(U)$. Average only
this explicit probability over $P$. For $r\le d$ we obtain
\begin{equation}\label{eq:bridge}
 \frac{N_U(E)}{L_{0,d}|U|E^D}
       \le C_d J_{p,2tQ}(U)\le C_d J_{p,2tQ}(B_R).
\end{equation}

These estimates extend to unbounded open sets of finite positive
measure by exhaustion by bounded open subsets. The Dirichlet embedding
is compact by local compactness and a uniform $L^2$ tail bound from
H\"older and the whole-space Sobolev inequality at an exponent above
two. Eigenvalues decrease to their limits by compact approximation.
To keep the closed endpoint, pass to the limit in the bound on
the shifted $R_1$ or $R_2$ \emph{before} using its lower bound by
the count. On the right use monotone convergence in the sampled
integral prior to dividing by volume, then rearrange.

For $p<d$ it is essential that we keep only finitely many observations
before letting $d$ grow. Even the comparison of averaged sectional
heat traces at fixed dimension fails for large heat times. In the
ellipsoid example the indicated sections contain intrinsic $p$-balls
of radius $L/4$, since the graph map expands lengths. For $L>4$ their
first eigenvalues are uniformly smaller than that of the unit
$p$-ball. These affine sections have positive measure. For the unit
$d$-ball the section traces are bounded by the trace of the unit
$p$-ball on a bounded set of offsets. The first exponential thus gives
the reversed strict inequality for sufficiently large heat times.

\section{The limit of the sampled ball probabilities}

Let $B=(B_s)_{0\le s\le1}$ be a standard real Brownian bridge, with
covariance $\min(s,u)-su$. For $a>0$ define
\[
 H(a)=\mathbb E\exp\left(-\max_{0\le s\le1}
             \left\{aB_s+\frac{a^2}{2}s(1-s)\right\}\right).
\]
We show that the preceding comparison with finitely many observations
on the ball gives
\[
 \limsup_{d\to\infty}\ 
 \sup_{R\sqrt E\le d^{3/2}/a}
 \frac{N_U(E)}{L_{0,d}|U|E^{d/2}}
 \le C H(a)
\]
for each of the three prefactors $C$. The supremum includes all open
sets of finite positive volume in dimension $d$ subject to the indicated
condition on the volume radius $R$ and energy $E$.

Fix a finite set $F$ of times in $(0,1)$. In the ball comparison take
a fixed $p$-plane $P$ by rotational invariance. Write $B_P$ for the
standard bridge in $P$ with independent coordinates in an orthonormal
basis, and $X$ for an independent uniform point of the ball of radius
$R$. We need the probability that
\[
 |X+\sqrt{2t}\,B_P(s)|<R\qquad(s\in F),
 \qquad t=(1-d^{-1/4})\frac{d}{2E},\quad p/d\longrightarrow1.
\]
At fixed $E$ this probability is nondecreasing in $R$. After dividing
by $R$, the starting point is uniform in the unit ball and each
displacement decreases along a segment as $R$ increases. Thus take
$R\sqrt E=d^{3/2}/a$.

Write $X=R e^{-V/d}\theta$, with $V$ a mean-one exponential variable
and $\theta$ uniform on the unit sphere, mutually independent and
independent of $B_P$. Put $\delta_d=1-d^{-1/4}$. Then
\begin{align*}
 \frac{d}{2R^2}\left(|X+\sqrt{2t}\,B_P(s)|^2-R^2\right)
  ={}&\frac d2(e^{-2V/d}-1)
   +a\sqrt{\delta_d}\,e^{-V/d}\theta\cdot B_P(s)\\
   &+\frac{a^2\delta_d}{2d}|B_P(s)|^2 .
\end{align*}
On the fixed list of times, the last term converges in probability
to $a^2s(1-s)/2$ by the law of large numbers. Conditional on $\theta$,
the scalar projection $\theta\cdot B_P$ has the law of a standard
real bridge times the length of the projection of $\theta$ onto $P$.
This length tends to one in probability since the expected square of
the complementary length is $(d-p)/d$. The vector on the left thus
converges in distribution to
\[
 \left(-V+a B_s+\frac{a^2}{2}s(1-s)\right)_{s\in F},
\]
where $B$ and $V$ are independent. The boundary of the negative
orthant has probability zero for this law, by the density of $V$.
The limiting probability is therefore
\[
 \mathbb E\exp\left(-\max_{s\in F\cup\{0,1\}}
               \left\{a B_s+\frac{a^2}{2}s(1-s)\right\}\right).
\]
Here the endpoints implement the restriction $V\ge0$. Taking nested
dyadic grids, each fixed during the limit in $d$, and then refining them
gives $H(a)$ by continuity and bounded convergence. This proves the
claimed upper bound. In particular each use of the finite observation
comparison involves at most $d$ interior times for all sufficiently
large $d$.

\section{An Airy trace and the range of ranks}

\begin{lemma}
Let $b_j$, in increasing order, be the positive zeros of
$x\mapsto\operatorname{Ai}(-x)$, where $\operatorname{Ai}$ is the Airy function. Then
\[
 H(a)=\sqrt{2\pi}\,a e^{-a^2/24}
       \sum_{j=1}^\infty\exp\left(-(a^2/2)^{1/3}b_j\right).
\]
\end{lemma}

\begin{proof}
The variable $Y=\int_0^1 B_s\,ds$ is centered Gaussian, with
$\mathbb E Y^2=1/12$ and $\mathbb E B_sY=s(1-s)/2$. Tilting by
$\exp(aY-a^2/24)$ adds $as(1-s)/2$ to the mean of the bridge and
preserves its covariance, by the joint Gaussian moment generating
function on every finite list of times. Hence, writing
$M=\max_{0\le s\le1}B_s$, we obtain
\begin{align*}
 H(a)&= e^{-a^2/24}\mathbb E e^{aY-aM}\\
     &= a e^{-a^2/24}\int_0^\infty
       \mathbb E\left[\mathbf 1_{\{M<x\}}
       \exp\left(-a\int_0^1(x-B_s)\,ds\right)\right]dx .
\end{align*}
The process $x-B_s$ is a bridge from $x$ to $x$. By the Dirichlet
Feynman--Kac formula the expectation in the integral is $\sqrt{2\pi}$
times the diagonal heat kernel at time one for
\[
 \mathcal A_a=-\tfrac12\,\frac{d^2}{dx^2}+ax\qquad(0<x<\infty),
 \qquad u(0)=0.
\]
The factor is the reciprocal free diagonal. One may first impose a
second Dirichlet endpoint at $L$ and then let $L$ increase to infinity.
The bridge integrals converge by monotone convergence. On the spectral
side each interval eigenvalue decreases to the corresponding half-line
eigenvalue by compact approximation, so the traces converge as well.
The half-line operator has compact resolvent by confinement and local
compactness. At energy $\lambda$ the square-integrable solution at
infinity is proportional to
$\operatorname{Ai}((2a)^{1/3}(x-\lambda/a))$.
The zero boundary condition yields $\lambda=(a^2/2)^{1/3}b_j$,
which gives the formula.
\end{proof}

For each $C>1$ there is a unique $a_*>0$ with $CH(a_*)=1$.
Indeed $H(a)=e^{-a^2/24}\mathbb E e^{-a(M-Y)}$ is continuous and
strictly decreasing from one to zero since $M\ge Y$. For each of
the three prefactors $C$ of Section~\ref{sec:lift}, the resulting
rank bound holds with every constant $0<b<e/a_*$. To see this, choose
$a>a_*$ with $b<e/a$. At the Weyl prediction
$E_n=4\pi^2(n/(\omega_d|U|))^{2/d}$ one has
\[
 \frac{R\sqrt{E_n}}{d^{3/2}}
 =\frac{2\Gamma(1+d/2)^{2/d}}{d}\frac{n^{1/d}}{\sqrt d}.
\]
The first factor on the right tends to $1/e$ by Stirling's formula.
Thus for every $1\le n\le (b\sqrt d)^d$ and all sufficiently large $d$
we have $R\sqrt{E_n}\le d^{3/2}/a$. The strict inequality $CH(a)<1$
gives $N_U(E_n)<n$, and hence $\lambda_n(U)>E_n$.

We give rational bounds for the three choices of $C$. The last column
satisfies $b<e/a$ in every row.
\[
\begin{array}{c|c|c|c|c}
 C&a&H(a)\ \text{at most}&CH(a)\ \text{at most}&b\\ \hline
 e&1.4894&0.367859&0.99995&1.825\\
 2e/\sqrt3&1.6882&0.318562&0.99991&1.610\\
 e^2/2&1.9100&0.270516&0.99944&1.423
\end{array}
\]
For $u_j=(3\pi/2)(j-1/4)$ the enveloping property of the Airy
expansion \cite[Theorem~1.2 and (1.5)]{Nemes}, with $\alpha=0$ and
$N=3$, gives
\[
 b_j\ge u_j^{2/3}\left(1+\frac{5}{48u_j^2}-\frac{5}{36u_j^4}\right).
\]
As noted in \cite[p.~3]{Nemes}, the case used here was already
treated by Pittaluga and Sacripante.
The first omitted term inside the parentheses is positive. The right
side is increasing in $u_j>3$, and the parentheses exceed one.

Here are details for reproducing the bounds with integers and rationals.
For $1\le j\le12$ put
\begin{align*}
 u_j^-&=\tfrac32(3.14159)(j-1/4),\qquad
 x_j=10^{-6}\left\lfloor10^6\big(a^2(u_j^-)^2/2\big)^{1/3}\right\rfloor,\\
 v_j&=x_j\left(1+\frac5{48(u_j^-)^2}-\frac5{36(u_j^-)^4}\right),\\
 Q(x)&=10^{-12}\left\lceil
               10^{12}\left(\sum_{r=0}^{40}x^r/r!\right)^{-1}
                  \right\rceil .
\end{align*}
Cubing consecutive candidates verifies each floor. We have
$v_j\le (a^2/2)^{1/3}b_j$ and $e^{-x}\le Q(x)$ for $x\ge0$.
The first twelve upper bounds in the three rows sum to
\[
 \sum_{j=1}^{12} Q(v_j)=
 \begin{cases}
 0.108072993467 & (a=1.4894),\\
 0.084771370130 & (a=1.6882),\\
 0.065778085615 & (a=1.9100).
 \end{cases}
\]
For the remaining sum discard the positive correction in the Airy
bound and compare the decreasing summand to its integral. With
$u=12-1/4$ this gives the upper bound
\[
 \int_u^\infty e^{-x_{12}(s/u)^{2/3}}\,ds
 \le Q(x_{12})\frac{3u}{2x_{12}}\left(1+\frac1{2x_{12}}\right),
\]
by substituting $y=x_{12}((s/u)^{2/3}-1)$ and using
$\sqrt{1+y/x_{12}}\le1+y/(2x_{12})$.
For a check, the terminal entries are given below. The last column
rounds the upper bound for the tail upward to twelve decimal places.
\[
\begin{array}{c|r|r|r|r}
a & x_{12}& Q(x_{12})&Q(a^2/24)&\text{tail bound}\\ \hline
1.4894 & 15.037765 & 0.000000294566 & 0.911713318872 & 0.000000356726\\
1.6882 & 16.347763 & 0.000000079480 & 0.888029068555 & 0.000000088311\\
1.9100 & 17.749985 & 0.000000019557 & 0.858984701631 & 0.000000019967
\end{array}
\]
Here $Q(x_{12})$ is used in the tail and $Q(v_{12})$ in the finite sum.
Multiply the combined bounds by $2.50664\,a Q(a^2/24)$.
Using $3.14159<\pi<3.14160$, $2.71828<e<2.71829$ and
$\sqrt3>1.73205$ gives the displayed table.

This proves Theorem~\ref{th:ranks} and the two other rank bounds.

\section{A longer range for convex domains}\label{sec:convex}

\begin{theorem}\label{th:convex}
There are absolute constants $C,c>0$ such that, for all sufficiently
large $d$, every bounded open convex set $U\subset\mathbb R^d$ with
volume $V>0$ and surface area $S$ satisfies, for every $E>0$,
\[
 \frac{S}{V\sqrt E}\ge\frac C d
 \quad\Longrightarrow\quad N_U(E)<L_{0,d}VE^{d/2},
\]
where $L_{0,d}=(2\pi)^{-d}\omega_d$. In particular,
\[
 \lambda_n(U)>4\pi^2\left(\frac{n}{\omega_d V}\right)^{2/d}
 \qquad\big(1\le n\le(cd)^d,\quad n\in\mathbb N\big).
\]
\end{theorem}

The idea is to cut in four directions in which the total projected
area is small. Counting on four-dimensional cubes leads to an
order-two Riesz mean on the remaining coordinates. A boundary term in
the heat trace estimate for this mean pays for the enlargement of the
domain and the error in the cube count.

\begin{proof}
Scale to $E=1$ and put $s=S/V$ in the scaled domain and $F=\sqrt d\,s$. In this section
take $t=d/4$. For a bounded open set $G$ in dimension $p=d$ or $d-4$
and $T=1$ or $1+4/d$, \eqref{eq:gamma} gives
\[
 R_2(G,T)\le (1+O(e^{-c_0d}))\,L_{2,p}\,T^{2+p/2}|G|Z_G(t)
\]
with absolute $c_0>0$. Indeed, by the negative exponential moment the
lower tail probability is at most $\exp(d/4+1)2^{-(3+p/2)}$.
For convex $G$ we also have
\begin{equation}\label{eq:wallheat}
 |G| Z_G(t)\le |G|-
     \int_G \exp\left(-\operatorname{dist}(x,\partial G)^2/t\right)\,dx .
\end{equation}
At a closest boundary point a supporting plane is tangent to the
interior ball centered at $x$. The Dirichlet heat kernel is dominated
by that of the corresponding half-space, which gives
\eqref{eq:wallheat} by reflection.

\smallskip
\noindent\emph{Large surface area.}
If $F\ge8$, apply the preceding estimates to $G=U$ and use
$N_U(1)\le(d/4)^2R_2(U,1+4/d)$. The resulting coefficient of
$Z_U(t)$ in the bound for $N_U(1)/(L_{0,d}V)$ tends to $e^2/2<4$.
The fraction of $U$ at distance greater than $h$ from its boundary
is at most $e^{-sh}$. Indeed the $d$th root of the inner parallel
volume is concave in $h$ up to the inradius by Brunn--Minkowski.
Its logarithmic derivative at zero is $-s/d$, by coarea and continuity
of surface area under Hausdorff convergence of convex bodies. Taking
the tangent at zero gives the claim. The mean squared distance is
therefore at most $2/s^2$. By \eqref{eq:wallheat} and $1-e^{-u}\le u$,
\[
 Z_U(t)\le\frac{8}{F^2}.
\]
This proves the desired strict bound in this case.

\smallskip
\noindent\emph{Two convex volume estimates.}
Suppose $F\le8$. Choose an orthonormal four-frame
$e_1,\ldots,e_4$ with
\[
 M:=\sum_{i=1}^4\int_{\partial U}|\nu\cdot e_i|\,dS
        \le\frac{4S}{\sqrt d},
\]
where $\nu$ is the outward normal, defined almost everywhere.
This follows by averaging over rotations and Cauchy--Schwarz.
Let $Q=\sum_{i=1}^4[-e_i,e_i]$ be the centered cube in the span of
the frame, $P$ its orthogonal complement, and $K=\overline U$.
The right derivative of $|K+\delta Q|$ at zero is $M$.
In fact adding a segment $[-\delta e_i,\delta e_i]$ increases volume
by $2\delta$ times the volume of the projection perpendicular to
$e_i$, by integration along lines. Add the four segments successively
and use continuity of projection volumes and Cauchy's projection
formula. By concavity of the volume root,
\[
 |K+LQ|/V\le(1+LM/(dV))^d\le \exp(4Ls/\sqrt d).
\]
Take $L=d/1024$ and $W=K+LQ$. Thus
\begin{equation}\label{eq:outerfour}
 |W|/V\le e^{F/256}\le 1+F/240.
\end{equation}

Let $B$ denote the closed unit ball here and set
\[
 h=\sqrt d/2,\qquad K_h=\{x:x+h(B\cap P)\subset W\}.
\]
This is the part of $W$ of depth at least $h$ measured only in $P$.
Since $B\subset (B\cap P)+Q$, we have $K_h+hB\subset K+(L+h)Q$.
Consequently for $0<\delta<1$,
\[
 (1-\delta)\left(K+\frac{\delta h}{1-\delta}B\right)+\delta K_h
       \subset K+\delta(L+h)Q.
\]
When $K_h$ has positive volume, apply Brunn--Minkowski on the left
and compare the right derivatives of the volume roots at zero.
The first variation of $|K+rB|$ at zero is $S$ by the Steiner
formula. We obtain
\[
 -V^{1/d}+\frac{hS}{dV^{1-1/d}}+|K_h|^{1/d}
       \le\frac{(L+h)M}{dV^{1-1/d}}.
\]
It follows, also when $K_h$ has zero volume, that
\begin{equation}\label{eq:innerfour}
 |K_h|/V\le
 \exp\left(\left(\frac{4(L+h)}{\sqrt d}-h\right)s\right)
 \le e^{-F/3}
\end{equation}
for all sufficiently large $d$.

\smallskip
\noindent\emph{The cube count.}
Tile the span of the frame up to null faces by open cubes $C_j$
of side $L$ parallel to the frame axes. For each cube for which
$U\cap(C_j+P)$ is nonempty, let $G_j$ be the orthogonal projection
of this intersection onto $P$. These are convex open sets. Up to null
sets,
\[
 U\subset W_*:=\bigcup_j(C_j+G_j)\subset W .
\]
The second inclusion follows since each product point differs from
some point of $U$ by a vector in $LQ$.

Give the cube Neumann conditions and $G_j$ Dirichlet conditions.
Zero extension from $U$ and restriction to the products preserve
both the squared norm and the total Dirichlet integral, after summing
over $j$. The functions so obtained belong to the indicated product
form domains, first for compactly supported smooth tests by slicing,
and then for $H^1_0(U)$ by closure. Thus the sum of the product
counts bounds $N_U(1)$ from above. For each Dirichlet eigenvalue
$\lambda\le1$ of $G_j$ the cube contribution is the number of
nonnegative integer vectors of length at most
$L\sqrt{1-\lambda}/\pi$. Group them by the number $i$ of positive
coordinates. Below each such vector in these coordinates the box
$\prod_{\ell=1}^i(n_\ell-1,n_\ell]$ lies inside the corresponding
positive orthant of the ball. Hence, with $R_0(G,1)=N_G(1)$ and
$L_{0,0}=1$,
\begin{equation}\label{eq:fourcount}
 N_U(1)\le\sum_j\sum_{i=0}^4\binom4i L^i L_{0,i}R_{i/2}(G_j,1).
\end{equation}

For $0\le i\le3$ we use $R_{i/2}(G_j,1)\le C_1 L_{i/2,p}|G_j|$,
where $p=d-4$ and $C_1$ is absolute. For $i=2,3$ this is the
Berezin inequality by Fourier Jensen and Bessel. For
$\sigma=0,1/2$, with $0^0=1$ in the scalar factor, use
\[
 R_\sigma(G,1)\le \sigma^\sigma(p/2)^{1-\sigma}
       R_1(G,1+(1-\sigma)/(p/2)).
\]
This follows from the scalar tangent for $\sigma=1/2$ and the
shifted first moment for the closed count. The order-one Berezin
bound and Stirling's formula give the claim. Now
$L_{0,i} L_{i/2,p}=L_{0,i+p}$ and
$L_{0,i+p}/L_{0,d}=O(d^{(4-i)/2})$. Since
$\sum_j L^4|G_j|=|W_*|\le2V$, these four terms in
\eqref{eq:fourcount}, divided by $L_{0,d}V$, together contribute
$O(\sqrt d/L)=O(d^{-1/2})$.

For $i=4$ use the heat bound at $T=1$. By \eqref{eq:wallheat},
since $e^{-h^2/t}=e^{-1}>1/4$,
\[
 \sum_j L^4 |G_j| Z_{G_j}(t)
       \le \tfrac34 |W_*|+\tfrac14 |K_h|.
\]
Indeed each product point with depth at least $h$ in its $G_j$
coordinate belongs to $K_h$ by closedness of $W$.
Since $L_{0,4} L_{2,d-4}=L_{0,d}$,
the contribution of $i=4$ to the normalized count is at most
\[
 (1+O(e^{-c_0d}))\left[\tfrac34(1+F/240)+\tfrac14 e^{-F/3}\right]
 \le 1-F/50+O(e^{-c_0d})
\]
by \eqref{eq:outerfour}, \eqref{eq:innerfour} and
$1-e^{-F/3}\ge F/9$ for $0\le F\le8$.
We have proved
\[
 \frac{N_U(1)}{L_{0,d}V}\le1-\frac{F}{50}+\frac{C_2}{\sqrt d}
\]
with an absolute $C_2$ in the case $F\le8$. Taking $C>50C_2$
proves strictness for $s\ge C/d$.

Finally, $s\ge d/R$ by isoperimetry. Thus $R\sqrt E\le d^2/C$
suffices. At the Weyl prediction $E_n=4\pi^2(n/(\omega_d V))^{2/d}$ we have
$R\sqrt{E_n}=2\Gamma(1+d/2)^{2/d}n^{1/d}$, so any fixed
$0<c<e/C$ gives the assertion for all $1\le n\le(cd)^d$ by
Stirling's formula.
\end{proof}

\section{A bound for sets with convex parallel sections}\label{sec:parallel}

\begin{theorem}\label{th:parallel}
There is an absolute constant $c>0$ with the following property.
Let $d$ be sufficiently large and $1\le m<d$. Suppose
$U\subset\mathbb R^{d-m}\times\mathbb R^m$ is bounded and open,
$V=|U|>0$, and almost every section $U_y=\{x:(y,x)\in U\}$ is
convex or empty. Then
\[
 \lambda_n(U)>4\pi^2\left(\frac{n}{\omega_d V}\right)^{2/d}
 \qquad\big(1\le n\le(c\sqrt{dm})^d,\quad n\in\mathbb N\big).
\]
\end{theorem}

No continuity of the sections is required. The difficulty with
applying the four cuts to all sections at once is that the added
volume may be arbitrarily large in a thin section, even on average
over orientations. We retain a penalty from differentiation along
short chords in such sections. This changes the diffusion in the
projected domain. We first show how to keep the sharp normalization
in spite of this change. We then use a heat trace estimate with two
retained positions to control the lattice error by total volume.

\subsection{Compensating for one direction in the trace inequality}

We scale the energy to one. For the next lemma put
\[
 p=d-4,\quad b=2+p/2=d/2,\quad h=d^{-1/4},\quad a=d^{-3/4},
 \quad t=b(1-h/2).
\]
Use $R_q(H,T)$ for the spectral sum of a self-adjoint operator $H$ with
discrete spectrum bounded below, using the closed count for $q=0$.

\begin{lemma}\label{lem:moving}
On a bounded open set $G\subset\mathbb R^r_y\times\mathbb R^l_x$,
$r+l=p$, $r,l\ge1$, let $H$ be the Dirichlet operator with form
\[
 \int_G\left(|\nabla_y u|^2+\nabla_x u\cdot A(y)\nabla_x u+W|u|^2\right),
 \qquad A(y)=I-\tfrac12 w(y)e(y)e(y)^{\mathsf T} ,
\]
on $H^1_0(G)$ with finite potential energy. Here $w$ is the
indicator of a measurable set, $e$ is a measurable unit vector in
$\mathbb R^l$ and $W$ is nonnegative, measurable and locally bounded.
For $1\le T\le1+1/d$ and $d$ sufficiently large,
\[
 R_2(H,T)\le(1+O(d^{-1}))L_{2,p}T^b
         (4\pi t)^{p/2}\operatorname{Tr}e^{-t(H-w/d)}
\]
with an absolute error constant.
\end{lemma}

\begin{proof}
Let $T\le z\le T+h$, $s=a(z-T)$ and $H_s=H-sw$.
Use its normalized eigenfunctions $u_i$ and eigenvalues $\lambda_i$,
and put $m_i=\int_G w|u_i|^2$, $r_i=(z-\lambda_i)_+$.
For the coordinate commutators of Section~\ref{sec:lift} the two
sums are now $p-m_i/2$ and at most $4(\lambda_i+s m_i)$.
Indeed every column of $\mathcal A=I_r\oplus A(y)$ is divergence
free in the sense of distributions. The weak commutator with the
coordinate vector is $-2\mathcal A\nabla$, and multiplication by a
coordinate preserves the form domain. This gives the operator domain
identity on $u_i$. Integrating by parts gives the first sum, and
$\mathcal A^2\le\mathcal A$ gives the second. Pairing as before yields
\[
 (p+4)\sum_i r_i^2\le4z\sum_i r_i+4s\sum_i m_i r_i
                         +\tfrac12\sum_i m_i r_i^2 .
\]
Along this path $R(z)=R_2(H_s,z)$ is locally Lipschitz by the
min--max principle and $R'(z)=2\sum_i r_i(1+a m_i)$ almost everywhere.
Indeed $R(z)$ is the supremum of
$2\operatorname{Tr}((z-H_s)\rho)-\operatorname{Tr}\rho^2$
over nonnegative finite-rank operators with range in the common
operator domain of $H$ and $H_s$,
by completing the square on the positive part. The maximizer
$\rho=(z-H_s)_+$ yields the derivative at every differentiability point.
It follows that
\[
 z R'-bR\ge 2aT\sum_i m_i r_i-\tfrac14\sum_i m_i r_i^2
 \ge -\tfrac14\sum_{r_i>4a}r_i^2\ge -R_2(H_s,z-2a).
\]
At this point hold $s$ fixed. The operator $H_s+s$ has nonnegative
potential and matrix trace at least $p-1$. The same commutator proof,
now with this trace lower bound, gives monotonicity of
$R_2(H_s+s,u)/u^{b-1/2}$. Consequently
\[
 R_2(H_s,z-2a)\le (1-2a/(z+s))^{b-1/2}R(z)\le d^{-3} R(z)
\]
for all sufficiently large $d$. Integration and $s\le ah=1/d$ give
\[
 z^{-b}R_2(H-w/d,z)\ge (1-O(d^{-3})) T^{-b}R_2(H,T)
       \qquad(T\le z\le T+h).
\]
The gamma density of shape $b+1$ and rate $t$ gives this interval
mass $1-O(e^{-c\sqrt d})$, since its mean is $1+h/2+O(h^2)$.
This follows by the exponential moment $(1-u)^{-b-1}$ of the
rate-one variable for $u<1$, using $u=\pm h/8$.
Integrate the last inequality as in \eqref{eq:gamma}, discarding
all contributions outside this interval. The Laplace integral of the
unscaled Riesz sum now starts at $-1/d$ to include negative eigenvalues.
Explicitly, for $\widetilde H=H-w/d$,
\[
 \frac{t^{b+1}}{\Gamma(b+1)}
 \int_{-1/d}^{\infty}R_2(\widetilde H,z)e^{-tz}\,dz
 = L_{2,p}(4\pi t)^{p/2}\operatorname{Tr} e^{-t\widetilde H}.
\]
\end{proof}

\subsection{Two positions in a cyclic heat trace}

\begin{lemma}\label{lem:cyclic}
Let $d$ be a positive integer, independent of $p$ in this lemma. In our application $d=p+4$.
Let $G\subset\mathbb R^r_y\times\mathbb R^l_x$ be bounded and open,
$p=r+l$, $r,l\ge1$, and $d/4\le t\le d/2$.
Let $H\subset\mathbb R^r$ be a measurable set of good heights with complement $H^c$ and put
$D=G\cap(H\times\mathbb R^l)$.
Suppose $A(y)$ is a measurable real symmetric $l$ by $l$ matrix with
\[
 \tfrac12 I\le A(y)\le I,\qquad
 \operatorname{tr}(I-A(y))\le\tfrac12,\qquad A(y)=I\quad(y\in H).
\]
Let $W(y,x)$ be measurable and locally bounded on $G$, with
$W(y,x)\ge-d^{-1}\mathbf1_{H^c}(y)$. Denote by $L_G$ the Dirichlet
operator of the form
\[
 \int_G\big(|\nabla_y u|^2+\nabla_x u\cdot A(y)\nabla_x u+W|u|^2\big)
\]
on $H^1_0(G)$ with finite potential energy. For almost every $y$
let $B_y$ be the
Dirichlet operator of the transverse part, including $W(y,\cdot)$,
on $G_y=\{x:(y,x)\in G\}$. Set
\[
 Z=(4\pi t)^{p/2}\operatorname{Tr}e^{-tL_G},\qquad
 f(y)=(4\pi t)^{l/2}\operatorname{Tr}e^{-tB_y},\qquad
 K_t^q(v)=(\pi t)^{-q/2}e^{-|v|^2/t}.
\]
Put $f(y)=0$ on the exceptional null set and on empty sections. Then
\begin{equation}\label{eq:opposite}
 \begin{aligned}
 Z&\le \int_{\mathbb R^r} f(y)\,dy,\\
 5Z&\le \int_D\int_D K_t^p(z-z')\,dz\,dz'
       +4\int_{\mathbb R^r} f(y)\,dy+4(e-1)\int_{H^c} f(y)\,dy .
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Extend each transverse semigroup by zero off its section and
write $T_h$ for the direct integral of $e^{-hB_y}$ on the whole
product space. For measurability one may use Galerkin approximation
with a countable collection of smooth tests supported on rational
boxes, retaining only boxes compactly contained in the section.
The matrices are measurable by integration and the tests can be
chosen to have form-dense span on each section. Indeed, for the
nonnegative shifted potential $W+1/d$, first approximate a real
form vector $u$ in $H^1_0$ by compact smooth functions, passing to
an almost everywhere convergent subsequence. Clip the approximants
between $-|u|$ and $|u|$. They converge also in the weighted norm
by domination, and still in $H^1$ by continuity of maximum and
minimum there. The clipped functions have compact support, where
smooth approximation uses local boundedness. A partition of unity
then gives the asserted density. This yields strong measurability
by resolvent approximation and continuous functional calculus.

For even $N\ge2$ let $h=t/N$ and
$C_h=e^{h\Delta_y/2}T_h e^{h\Delta_y/2}$, with free axial heat
operators. We claim
\[
 \operatorname{Tr}e^{-tL_G}
 \le\liminf_{N\to\infty,\ N\ {\rm even}}\operatorname{Tr} C_{t/N}^N .
\]
For this step one may add $1/d$ to both $L_G$ and $B_y$, since
both traces then acquire the same factor $e^{-t/d}$.
In this shifted notation let $u$ be a normalized eigenfunction
of $L_G$ of eigenvalue $\lambda$, extended by zero. Then
\[
 \frac{\langle u,(I-C_h)u\rangle}{h}
 =\frac{\langle u,(I-e^{h\Delta_y})u\rangle}{h}
  +\frac{\|(I-T_h)^{1/2}e^{h\Delta_y/2}u\|^2}{h}
 \longrightarrow\lambda .
\]
Indeed $\|(e^{h\Delta_y/2}-I)u\|=o(\sqrt h)$ by spectral dominated
convergence on the axial form domain. Since $0\le T_h\le I$ we
may replace $e^{h\Delta_y/2}u$ by $u$ in the second scaled norm.
Almost every slice of $u$ is in the transverse form domain by
compact approximation and Fubini. The two terms now converge to
the axial and transverse energies by the spectral theorem.
Apply Jensen's inequality
$\langle u,C_h^Nu\rangle\ge\langle u,C_hu\rangle^N$ and sum over
any finite list of eigenfunctions, then exhaust the spectrum.
This proves the claim. We return to the original potentials.

Write $k_h^q(v)=(4\pi h)^{-q/2}e^{-|v|^2/(4h)}$.
In the cyclic integral for $(4\pi t)^{p/2}\operatorname{Tr}C_h^N$
the axial measure and transverse factor are
\[
 (4\pi t)^{r/2}\prod_{i=1}^N k_h^r(y_i-y_{i+1})\,dy_i,\qquad
 S=(4\pi t)^{l/2}\operatorname{Tr}\prod_{i=1}^N e^{-hB_{y_i}},
\]
with indices modulo $N$. To justify this, $T_{h/2}e^{h\Delta_y/2}$
is Hilbert--Schmidt by the free kernel bound on each section and
boundedness of $G$. The product with its adjoint has operator kernel
$k_h^r(y-y')e^{-h B_y/2}e^{-h B_{y'}/2}$, and the trace of its
$N$th power equals that for $C_h$. Composition and cyclicity give
the formula. The free bound used here is the constant-matrix heat
kernel multiplied by $e^{h/d}$ at time $h$, by Dirichlet domination
and the lower bound on $W$.

For fixed axial positions put $f_i=f(y_i)$, let a bar denote
the average over $i$, and write $\theta=\overline{\mathbf1_{H^c}(y_i)}$.
Positivity of the heat kernels and the Schatten H\"older inequality
give $0\le S\le(\prod_i f_i)^{1/N}$. Thus $S\le\overline f$ and,
multiplying the entries at bad heights by $e$ before applying the
arithmetic--geometric mean inequality, we get
\[
 (1+\theta)S\le e^\theta S\le
 \overline f+(e-1)\overline{f_i\mathbf1_{H^c}(y_i)} .
\]

For each opposite pair $i,i+N/2$ retain only these two transverse
section restrictions in the cyclic integral. Bound each step by its
free Gaussian times $\exp((h/d)\mathbf1_{H^c}(y_i))$ for step $i$.
On each half the Gaussian convolution has time $t/2$ and diffusion
matrix $A_\pm$ equal to the average of the step matrices on that
half. Since $A_\pm^{-1}\ge I$, its kernel is at most the scalar
free kernel times $(\det A_\pm)^{-1/2}$. For the two bad fractions
$\theta_\pm$ we have
\[
 -\tfrac12\log\det A_\pm\le\operatorname{tr}(I-A_\pm)
       \le\tfrac12\theta_\pm ,
\]
by $-\log u\le2(1-u)$ on $[1/2,1]$. Since
$\theta_++\theta_-=2\theta$, the combined cost including the
potential is at most $e^{\theta+t\theta/d}\le e^{2\theta}$.
The normalized product of the two scalar half-time kernels is
$K_t^l$. Hence
\[
 M_i:=\int_{G_{y_i}}\int_{G_{y_{i+N/2}}}
             K_t^l(x-x')\,dx\,dx'\ \ge\ e^{-2\theta} S .
\]
At least the fraction $(1-2\theta)_+$ of the ordered pairs have
both endpoints good. Consequently
\[
 (1-4\theta)S\le
 \overline{\mathbf1_H(y_i)\mathbf1_H(y_{i+N/2})M_i}.
\]
Add four times the weighted arithmetic--geometric mean bound to
cancel $\theta S$. Integrate in the axial measure above. Its
one-position marginal is Lebesgue measure and its opposite-pair
marginal has density $K_t^r(y-y')$ by the semigroup law. The
product with $K_t^l(x-x')$ gives $K_t^p(z-z')$ on $D\times D$.
Integrating $S\le\overline f$ gives the first bound as well.
The resulting bounds hold for each even $N$, so the lower limit
proves \eqref{eq:opposite}.
\end{proof}

\subsection{Neumann cuts and sectional penalties}

\begin{proof}[Proof of Theorem~\ref{th:parallel}]
Use $p=d-4$ and $t=(d/2)(1-d^{-1/4}/2)$ as in
Lemma~\ref{lem:moving}. We work for $m$ above a sufficiently large absolute threshold. For
smaller $m$ decrease $c$ and use the general bound with constant
$1.423$, which needs no operator-valued Lieb--Thirring inequality.
Put $r=d-m$,
$l=m-4$ and use a uniformly random orthonormal four-frame in
$\mathbb R^m$, spanning $C$ with orthogonal complement $P$ there.
Use the remaining columns of a Haar orthogonal matrix for coordinates
on $P$. Write
\[
 Q=\sum_{i=1}^4[-e_i,e_i],\qquad L=\kappa\sqrt{md}
\]
where $e_i$ are the frame vectors and $\kappa>0$ is a small absolute
constant to be fixed. As in Section~\ref{sec:convex} tile $C$ by open
cubes $C_j$ of side $L$, ignoring faces. Project the part of $U$
above each cube onto $\mathbb R^r\times P$, giving a bounded open
set $G_j$. Its section $G_{j,y}$ in $P$ is convex or empty for almost
all $y$. Only finitely many cubes are needed since $U$ is bounded.

At each nonempty convex section put
\[
 K=\overline{U_y},\quad v=|K|,\quad S=|\partial K|,\quad
 F=\sqrt d\,S/v,\quad D(z)=S^{-1}\int_{\partial K}|\nu\cdot z|\,dS,
 \qquad J=\sqrt m\sum_{i=1}^4 D(e_i).
\]
Here $D$ is a seminorm, and these quantities depend on $y$.
Set $v,F$ to zero on empty or exceptional sections. The union
of $C_j+G_{j,y}$ lies in $K+LQ$. For $B_0=|K+LQ|/v$ we have
\begin{equation}\label{eq:growth}
 B_0\le e^{\kappa J F},\qquad
 B_0\le 1+e\sum_{i=1}^4(\kappa J F)^i .
\end{equation}
The first bound follows by the tangent argument for
\eqref{eq:outerfour}. For the second, $|K+sQ|$ is a polynomial
of degree at most four with nonnegative coefficients. Indeed add
the segments successively and use the same formula on the projected
bodies. Bound each coefficient separately at the scale where the
exponent in the first bound is one.

For any $z\in\mathbb R^m$ and $s\ge0$, setting $W_s=K+sQ$, we have
\begin{equation}\label{eq:overlap}
 \frac{|W_s\cap(W_s-z)|}{v}
 \le\exp\left(\frac{s J F}{\sqrt{md}}-\frac{F D(z)}{2\sqrt d}\right).
\end{equation}
Indeed $Y=W_s\cap(W_s-z)$ satisfies $Y+[0,z]\subset W_s$.
For $0<u<1$ we have
\[
 (1-u)\left(K+\frac{u}{1-u}[0,z]\right)+uY\subset K+usQ.
\]
Apply Brunn--Minkowski and differentiate the volume-root bounds
at zero as for \eqref{eq:innerfour}. The derivative of volume on
adding $[0,z]$ at unit speed is $S D(z)/2$, by projection. This proves
\eqref{eq:overlap}, the zero-volume case being immediate.

Let $F_1>1$ be a large fixed number. Call heights with $F\le F_1$
good, and the others bad. We define on each $G_j$ an operator $H_j$
as in Lemma~\ref{lem:moving}, with the same $w$ and $e$ across cubes
and a separate potential $W_j$. Initially take $w=0$, $W_j=0$.
Make a change only on bad heights where
\[
 A_*=\max_{|u|=1}D(u)>F^{-1/4}.
\]
There choose a chord direction $u$ as follows.
\begin{enumerate}
\item If some unit $u\in P$ satisfies $D(u)>A_*/3$, take such a
direction, set $w=1$, $e=u$, and put $\beta=1$.
\item Otherwise take a unit $u\in C$ with $D(u)>A_*/3$,
leave $w=0$, and put $\beta=1/m$. Such a choice exists by
subadditivity applied to the two projections of a maximizing vector.
This case has probability $O(e^{-c_1 m})$ for a fixed section. Indeed
a fixed unit vector with $D$ at least $3A_*/4$ must project onto
$C$ with length at least $1/4$, by subadditivity and homogeneity.
The probability bound follows from the spherical coordinate density.
\end{enumerate}
When $w=0$ any fixed unit vector in the chosen coordinates on $P$
will serve as $e$. In the two cases just listed put $\ell=\sqrt{d/F}$.
For $x\in G_{j,y}$ set
$W_j(y,x)=0$ if some lift of $x$ in $U_y$ with cube coordinate
in $C_j$ lies on a chord in direction $u$ of length greater than
$\ell$. In the absence of such a lift take $W_j(y,x)=\beta/\ell^2$.

These choices are measurable. Work outside a fixed measurable null
set of exceptional heights. Convex section closures are approximated
by convex hulls of their rational points from a fixed enumeration,
so volumes, areas and projections are measurable by continuity.
The formula for $D$ uses only projection volumes and surface area.
Use countable dense lists of directions in the chosen coordinates
for the suprema and strict tests. The long-chord test uses rational
cube coordinates for the lift and rational positive distances to
two points on opposite sides within the section. The strict tests
suffice by openness and convexity. All the arguments apply jointly
in the frame. Each $W_j$ is locally bounded, since any lift inside
$U$ gives a common interior ball for nearby sections, and an
interior ball of radius $\rho$ implies $\rho S\le m v$ by divergence.

The form of $U$ dominates the direct sum of product forms with
$H_j$ in the base and $(1-1/m)$ times the Neumann Laplacian on
the cubes, under zero extension and restriction. In fact, before
cutting, integrate along the $u$-lines at fixed height.
On chords of length at most $\ell$ the one-dimensional Dirichlet
inequality gives the cost $\pi^2/\ell^2$. In the first case half
of the energy along $u$ pays for $W_j$. In the second, use the
fraction $1/m$ reserved from the cube energy. On a longer chord
the penalty is zero everywhere, even if the chord crosses several
cubes. The comparison follows first on compact smooth tests and
then by form closure.

Set
\[
 Z_j=(4\pi t)^{p/2}\operatorname{Tr}\exp(-t(H_j-w/d)).
\]
Apply \eqref{eq:fourcount} with cube side $L/\sqrt{1-1/m}$ in
the lattice count alone and $H_j$ in place of the Dirichlet
Laplacian. For $0\le i<4$ use
\[
 R_{i/2}(H_j,1)\le d^{2-i/2} R_2(H_j,1+1/d)
\]
term by term, including equality at the count endpoint.
Lemma~\ref{lem:moving} applies with $T=1$ to the leading term
and $T=1+1/d$ to the rest, where $T^b$ stays bounded.
The relative cost of each lower term is $O((\sqrt d/L)^{4-i})$.
Since $L_{0,4}L_{2,p}=L_{0,d}$, this gives
\begin{equation}\label{eq:rankbase}
 N_U(1)/L_{0,d}\le (1+C_\kappa/\sqrt m)\sum_j L^4 Z_j .
\end{equation}

\subsection*{A uniform estimate on the sectional traces}

Apply Lemma~\ref{lem:cyclic} to $H_j-w/d$. Write $f_j(y)$ for
the corresponding sectional trace with its normalization, and put
$f=\sum_j L^4 f_j$. The measurability argument in that lemma also
applies to the frame, since in moving coordinates the sets are
given by projections of an open set in the parameters and the
spatial variables. We claim that for any fixed small $\eta>0$ we
can choose $F_1$ large and then $\kappa$ small so that
\begin{equation}\label{eq:fibergain}
 \mathbb E f(y)\le
 \begin{cases}
  v(1-c_2\min(F,1)),&F\le F_1,\\
  \eta v,&F> F_1
 \end{cases}
\end{equation}
for almost all heights when $m$ is sufficiently large. Here $c_2>0$
is absolute. Expectation is in the frame.

First, $J$ has uniformly bounded exponential square moment
$\mathbb E\exp(c_3 J^2)\le C$. Apply Jensen to the normalized
surface measure and the four summands, then use the density of
a spherical coordinate, proportional to $(1-u^2)^{(m-3)/2}$
with normalizing constant $O(\sqrt m)$. In particular
$\mathbb E B_0\le1+C\kappa F$ when $\kappa F\le1$.

When no changes are made in the section, keep a single midpoint in
the heat trace. With $z$ conditionally Gaussian in $P$ of covariance
$tI/2$, equations \eqref{eq:growth} and \eqref{eq:overlap} give
\begin{equation}\label{eq:midfiber}
 f(y)/v\le \mathbb E_z\min\{B_0,\exp(\kappa J F-FD(z)/(2\sqrt d))\}.
\end{equation}
Indeed the same shift preserves the cube coordinate in every
product, so the surviving volumes sum to at most the intersection
volume for the expanded body. For $J$ bounded we have
$S^{-1}\int_{\partial K}|\Pi_P\nu|\,dS\ge1-J/\sqrt m\ge1/2$
for large $m$. Thus $D(z)/\sqrt d$ has mean bounded below and
bounded second moment by the one-dimensional Gaussian formula and
Jensen. With probability bounded below over both choices, $J$ is
bounded by an absolute constant and $D(z)/\sqrt d$ is bounded below
by another positive constant. For small $\kappa$ this gains at least
$c_4\min(F,1)$ over $B_0\ge1$ on that event. This gives the first
case of \eqref{eq:fibergain} by choosing $\kappa F_1$ small.

Suppose $F>F_1$ but $A_*\le F^{-1/4}$. Again \eqref{eq:midfiber}
applies. Now the event just used, with suitable constants, fails with
probability at most $C_N F^{-N}$ for any fixed $N$. To see this,
for a standard Gaussian $g$ on any subspace the centered $q$th
absolute moment of $D(g)$ is at most $C_q A_*^q$, $q\ge2$.
Indeed $D$ is $A_*$-Lipschitz. Interpolate from $g$ to an independent
copy $g'$ along $g\cos u+g'\sin u$, $0\le u\le\pi/2$.
At every time the velocity is an independent standard Gaussian
relative to the position. Apply Jensen to the independent copy and
to the integral of the derivative, smoothing the function first.
The same estimate holds for Euclidean length with Lipschitz bound
one. In $\mathbb R^m$, $\mathbb E D(g)=\sqrt{2/\pi}$ and
$A_*\ge c/\sqrt m$ by averaging over unit vectors.
Writing a uniform direction as $g/|g|$, these moment estimates
give the claimed upper tail at a fixed large constant for $J$,
by a union bound on the four directions. On frames with $J$ bounded
apply the moments conditionally to the Gaussian on $P$ to get the
lower tail for $D(z)/\sqrt d$. Thus off the exceptional event we
have a bound $e^{-c_5F}$ in \eqref{eq:midfiber}. On it use
Cauchy--Schwarz and $(\mathbb E B_0^2)^{1/2}\le C(1+F^4)$.
The sum is at most $\eta$ for large $F_1$.

It remains to consider $F>F_1$ and $A_*>F^{-1/4}$. The
Golden--Thompson inequality and free diagonal bound give
\[
 f_j(y)\le \sqrt2 e^{t/d}\int_{G_{j,y}} e^{-tW_j(y,x)}\,dx.
\]
Here the free diagonal factor after normalization is
$(\det A)^{-1/2}\le\sqrt2$. One may truncate the nonnegative
potential first, or use Jensen on the integral of the potential
along the killed bridge and cyclicity. The latter follows by
Feynman--Kac and the semigroup property.
The contribution to $\mathbb E f(y)/v$ where the penalty is positive
is at most
\[
 C(1+F^4)\left(e^{-c_6 F}+e^{-c_6 m} e^{-c_6 F/m}\right)
\]
by \eqref{eq:growth}, Cauchy--Schwarz and the probability of the
second choice of chord direction. This is uniformly small for large
$F_1$ and $m$, since the supremum of $F^4 e^{-c_6 F/m}$ is $O(m^4)$.

For the unpenalized part define
\[
 K'=(K-\ell u/2)\cap(K+\ell u/2),\qquad
 K_*=(K-\ell u/4)\cap(K+\ell u/4).
\]
Every point on a longer chord is within $\ell/2$ along it of the
midpoint of a segment of length $\ell$ in $K$. Thus the unpenalized
product points all lie in $K'+LQ+[-\ell u/2,\ell u/2]$.
Since $K'+[-\ell u/4,\ell u/4]\subset K_*$, linearity of volume
in the length of an added segment bounds this volume by
$2|K_*+LQ|$. By polynomial growth with nonnegative coefficients
and \eqref{eq:overlap} at $s=L/F$, $z=\ell u/2$, we have
\[
 \frac{|K_*+LQ|}{v}
 \le F^4\frac{|K_*+(L/F)Q|}{v}
 \le F^4\exp\left(\kappa J-\frac{F^{1/4}}{12}\right).
\]
Indeed adding the smaller cube to the intersection gives a subset
of the intersection of the enlarged translates. The argument also
works for $u\in C$. Take expectations using the exponential moment
of $J$. This finishes \eqref{eq:fibergain}.

\subsection*{Paying for the lattice error}

Let $D_j$ denote the part of $G_j$ at good heights. Write
$V_g=\int_{F\le F_1}v\,dy$, $V_b=V-V_g$ and
$I_g=\int_{F\le F_1}\min(F,1)v\,dy$. By \eqref{eq:growth},
\[
 \mathbb E\sum_j L^4|D_j|\le V_g+C\kappa F_1 I_g,\qquad
 \sum_j L^4|D_j|\le C d^2 V
\]
for every frame in the second bound, since $J\le4\sqrt m$ and
$\kappa F_1\le1$.
Assume $R\le R_*=\alpha d\sqrt{dm}$ with $\alpha>0$ fixed.
Every $D_j$ of positive measure has volume radius in dimension
$p$ at most
\[
 R_*\left(Cd^2\frac{\omega_d}{\omega_p}(R_*/L)^4\right)^{1/p}
 \le 2R_*
\]
for large $d$, since the quantity inside parentheses grows at most
polynomially. Rearrangement for the radial decreasing Gaussian gives
\[
 \int_{D_j}\int_{D_j}K_t^p(z-z')\,dz\,dz'
 \le |D_j|(1-c_7/(\alpha\sqrt m))
\]
for sufficiently large $m$ depending on $\alpha$. Indeed the
displacement has length at least $d/5$ with probability at least
$1/2$ for large $d$, by the mean and variance of its squared length.
For a ball of radius $R'$ and displacement of length $s$ the missing
overlap fraction is
\[
 2\frac{\omega_{p-1}}{\omega_p}
  \int_0^{\min(s/(2R'),1)} (1-u^2)^{(p-1)/2}du
 \ge c_8\min(1,\sqrt p\,s/R'),
\]
by the two caps formula and restriction to $u\le1/\sqrt p$.

Sum the second inequality of \eqref{eq:opposite} with weights $L^4$
and average. By \eqref{eq:fibergain},
\[
 5\mathbb E\sum_j L^4 Z_j
 \le (5-c_7/(\alpha\sqrt m))V_g+
       (C\kappa F_1-4c_2)I_g+4e\eta V_b.
\]
Choose $\eta$ so that $4e\eta<1$, then $F_1$ large and $\kappa$
small enough for \eqref{eq:fibergain} and $C\kappa F_1<4c_2$.
Take $\alpha$ small enough that $c_7/(5\alpha)>2C_\kappa$
in \eqref{eq:rankbase}. For all sufficiently large $m$ this proves
$N_U(1)<L_{0,d} V$ whenever $R\le R_*$. Evaluation at the Weyl
energy as in Theorem~\ref{th:convex} gives the conclusion.
\end{proof}

\section{Successive gaps between optimal eigenvalues}\label{M:sec:gaps}

This section states the second result in full and reduces it to Theorem~\ref{M:th:cut}, a statement about a single set. Sections~\ref{M:sec:sparse} to~\ref{M:sec:saving} prove that theorem.

For a nonempty open set $U\subset\Rd$ of finite volume let $H_U$
be its nonnegative Dirichlet Laplacian with form domain $H^1_0(U)$.
Write $\lambda_j(U)$ for the eigenvalues in nondecreasing order
with repetitions, and $N_U(E)$ for the number at most $E$.
The resolvent is compact by local compactness and control of the
$L^2$ tails by the Sobolev embedding of the zero extensions into
some $L^p$ with $p>2$. We use the real form throughout.
Put
\[
        \Lambda_j=\inf_{|U|=1}\lambda_j(U),\qquad
        m_j=\inf\{|U|:N_U(1)\ge j\}=\Lambda_j^{d/2} .
\]
The last equality follows by dilation. Both infima are unchanged
by restricting to bounded open sets. Indeed approximate a finite
trial basis in the form norm by smooth compactly supported functions,
intersect $U$ with a large ball containing their supports, and dilate
to recover the volume or energy requirement, respectively.

\begin{theorem}\label{M:th:gap}
For each $d\ge2$ there is $c_d>0$ such that for every $j\ge1$,
\begin{equation}\label{M:eq:gap}
     c_d j^{-(d-1)/2}\le m_{j+1}-m_j\le m_1 .
\end{equation}
In particular $\Lambda_{j+1}/\Lambda_j\ge 1+c'_d j^{-(d+1)/2}$
for a dimensional $c'_d>0$. If a set of volume one minimizes
$\lambda_j$, it satisfies this same ratio bound for
$\lambda_{j+1}/\lambda_j$.
\end{theorem}

The upper bound is the subadditivity estimate of
Colbois and El Soufi \cite[Corollary 2.1]{CES}. Place two bounded
competitors far apart and add their counting functions. This also
gives $m_j\le j m_1$. The lower bound addresses the opposite
direction for the same sequence of infima. It allows multiplicity
ending at $j$ on a minimizing set.
For a perimeter constraint Bogosel \cite[Remarks 5.5--5.6]{Bog} obtained
strict growth by boundary variation. For the volume problem see
Kriventsov and Lin \cite[Theorem 1.1]{KL} on regularity and a
weighted condition on the normal derivatives of active modes.
We do not need existence or boundary regularity of a minimizing set.

\begin{theorem}\label{M:th:cut}
Let $d\ge2$. There is $b_d>0$ such that for any bounded open
$U\subset\Rd$ of volume $V$ with $N_U(1)\ge2$, there is a bounded
open $\widetilde G$ satisfying
\[
  N_{\widetilde G}(1)\ge N_U(1)-1,\qquad
  |\widetilde G|\le V-b_d(1+V)^{-(d-1)/2}.
\]
\end{theorem}

Applying Theorem~\ref{M:th:cut} to a minimizing sequence for $m_{j+1}$
and using $m_{j+1}\le(j+1)m_1$ gives \eqref{M:eq:gap}.
Divide by $m_j$ and take the power $2/d$ to obtain the ratio
estimate, using $(1+x)^{2/d}\ge1+c_d''x$ on $0\le x\le1$
and reducing the constant if needed. On a minimizer of $\lambda_j$
use $\lambda_{j+1}(U)\ge\Lambda_{j+1}$.

To prove Theorem~\ref{M:th:cut} we select a ball of radius $h$
meeting $U$ in a fixed fraction of its volume, with little of $U$
in any such ball higher up. For every low mode combination we
evolve the trial backwards in heat time and measure the Gaussian
masses of its two signs. Where both masses are positive, their
logarithmic derivatives with respect to log time sum to at least
four up to an integrable error on the scales we use. One linear condition
then suffices to make every remaining trial of order $h^2$
near the ball, in a local normalization. Cutting out the ball
costs order $h^{d+2}$ in the quadratic form. A radial deformation
recovers the energy with a volume increase of order
$h^{d+2}V^{1-1/d}$. Balancing this against $h^d$ gives the exponent
in \eqref{M:eq:gap}. Constants denoted by $c_d,C_d$ may change
between estimates.

\section{Two signs near a sparse half-space}
\label{M:sec:sparse}

Write $d\gamma_n=(2\pi)^{-n/2}e^{-|x|^2/2}\,dx$ on $\mathbb R^n$,
and denote the Gaussian gradient Rayleigh quotient by
\[
             \mathcal R(g)=
       \frac{\int |\nabla g|^2\,d\gamma_n}{\int g^2\,d\gamma_n}.
\]
We use real functions. The ambient dimension in the quotient will be
clear from its argument.

\subsection{The half-space comparison}

For disjoint nonzero nonnegative functions $g_1,g_2\in H^1(\gamma_n)$,
\begin{equation}\label{M:eq:gauss-two}
                    \mathcal R(g_1)+\mathcal R(g_2)\ge2 .
\end{equation}
Here disjoint means $g_1 g_2=0$ almost everywhere. This is the
Gaussian two-phase inequality of Beckner, Kenig and Pipher together
with Gaussian Faber--Krahn, see \cite[Theorems 3.2 and 3.3]{BJ}.
We give a derivation from the spherical Friedland--Hayman
inequality \cite{FH}, in the form proved in \cite[Section 5, (39)]{Salato}.

By approximating $g_1-g_2$ and taking its two signs, it suffices
to treat the signs of a smooth compactly supported function.
This approximation uses cutoff and mollification, and continuity
of the sign parts in $H^1$. For $N>n+2$ consider on the unit sphere
in $\mathbb R^N$ the functions
\[
                    f_i(\omega)=g_i(\sqrt N(\omega_1,\ldots,\omega_n)).
\]
For large $N$ they are nonzero, Lipschitz and Dirichlet on
their disjoint open positivity sets by truncation at positive levels.
For their spherical gradient quotients $\lambda_i$ the cited inequality
gives $\alpha_1+\alpha_2\ge2$ where
$\alpha_i(\alpha_i+N-2)=\lambda_i$ and $\alpha_i\ge0$.
Indeed $\lambda_i$ dominate the corresponding first eigenvalues.
Under uniform spherical probability the scaled coordinates $x$
have density proportional to
$(1-|x|^2/N)_+^{(N-n-2)/2}$ by polar integration. These densities
converge to that of $\gamma_n$ by dominated convergence, using
$e^{-|x|^2/4}$ for the unnormalized densities for large $N$.
The squared spherical gradient divided by $N$ is
$|\nabla g_i(x)|^2-(x\cdot\nabla g_i(x))^2/N$.
Thus $\lambda_i/N\to\mathcal R(g_i)$, and $\alpha_i$ has the same
limit. This proves \eqref{M:eq:gauss-two}.

If both functions vanish almost everywhere on $x_1\ge0$, then
\begin{equation}\label{M:eq:gauss-four}
                    \mathcal R(g_1)+\mathcal R(g_2)\ge4 .
\end{equation}
In fact write $s=-x_1>0$, $y=(x_2,\ldots,x_n)$ and lift to
$\mathbb R^{n+2}$ by putting $G(y,z)=g(-|z|,y)/|z|$ for
$z\in\mathbb R^3$. The change of radial measure gives
$\int G^2\,d\gamma_{n+2}=2\int g^2\,d\gamma_n$ and
\[
       \int|\nabla G|^2\,d\gamma_{n+2}
                =2\int (|\nabla g|^2-g^2)\,d\gamma_n .
\]
For smooth tests supported inside the half-space expand
$(\partial_s g-g/s)^2$ and integrate the mixed term by parts.
The formula extends by density, since after cutoff on large balls
the zero extension can be approximated by inward translation
and mollification. The lift preserves disjointness. This proves
\eqref{M:eq:gauss-four} by \eqref{M:eq:gauss-two}.

\begin{lemma}\label{M:lem:almost}
Suppose $0<a\le1$, and $g_1,g_2$ are nonzero compactly supported
nonnegative $H^1(\Rd)$ functions with disjoint positivity sets up to
null sets. Suppose in every ball of radius $a$ centered at $x_1>0$
the union of their positivity sets occupies at most half the volume. Then
\[
             \mathcal R(g_1)+\mathcal R(g_2)\ge4-C_d\sqrt a.
\]
\end{lemma}

\begin{proof}
We may take $a$ small and each quotient at most four. Normalize
each squared Gaussian norm to one. Conjugate by the square root
of the density, $w=(2\pi)^{-d/4}e^{-|x|^2/4} g$. Then
\[
     \int w^2=1,\qquad
     \mathcal R(g)=\int\big(|\nabla w|^2+(|x|^2/4-d/2)w^2\big).
\]
This follows by integration by parts. In particular the gradient
norm and the second moment of $w^2$ are bounded. On the half-space
$x_1>0$ take a cover by balls of radius $a$ centered there with
bounded overlap, using a maximal separated set. On each such ball
the integral of $w^2$ is bounded by $C_d a^2$ times the gradient
integral by Poincar\'e and the half-volume zero set. Hence
$\int_{x_1>0}w^2\le C_d a^2$.

Multiply both conjugates by the same cutoff equal to one on
$x_1\le0$, zero from $x_1=\sqrt a$ onward and linear between.
The squared gradient norm increases by at most $C_d\sqrt a$, the second
moment cannot increase and the squared mass loss is $O_d(a^2)$.
Translate the cut functions by $-\sqrt a$ in the first coordinate.
The moment changes by $O_d(\sqrt a)$ by Cauchy--Schwarz.
Undoing the conjugation gives two disjoint functions supported in
the closed lower half-space, with each quotient at most its old
value plus $C_d\sqrt a$. Apply \eqref{M:eq:gauss-four}.
\end{proof}

\subsection{Evolution at the cutting point}

\begin{lemma}\label{M:lem:gaussian}
Let $U$ be bounded open, $H$ its Dirichlet Laplacian and
$\mathcal E=\mathbf1_{[0,1]}(H)L^2(U)$ over the reals.
Suppose $0<h\le1/4$ and every ball of radius $h$ centered
at a point $x$ with $x_1>p_1$ meets $U$ in at most half the ball's volume.
For $u\in\mathcal E$ put
\[
      S_p(u)^2=\int_U\frac{u(x)^2}{(1+|x-p|)^4}\,dx+\|(1-H)u\|_2^2.
\]
There is a subspace of $\mathcal E$ of codimension at most one
on which
\begin{equation}\label{M:eq:small}
         \|u\|_{L^\infty(U\cap B_{2h}(p))}\le C_d h^2 S_p(u).
\end{equation}
\end{lemma}

\begin{proof}
Translate $p$ to zero. Set
\[
 p_s(x)=(4\pi s)^{-d/2}e^{-|x|^2/(4s)},\qquad
 u_s=e^{sH}u,\qquad
 M_\pm(s)=\int p_s (u_s)_\pm^2 \quad(0<s\le1).
\]
Extend by zero. All positive exponentials here act on the finite
spectral space only. With $v=(u_s)_+$ or $(u_s)_-$ we have
\begin{equation}\label{M:eq:derivative}
                       M_\pm'(s)=2\int p_s|\nabla v|^2 .
\end{equation}
In fact $w=\pm u_s$ satisfies $\partial_s w=Hw$ and $v=w_+$.
Differentiate using the continuously differentiable squared
positive part. The term $2\langle Hw,p_s v\rangle$ uses an
admissible Dirichlet test and gives $2\int p_s|\nabla v|^2$
plus $2\int v\nabla v\cdot\nabla p_s$. The latter cancels
$\int v^2\Delta p_s$ from the derivative of the weight.

Where $M_\pm(s)>0$, $sM_\pm'(s)/M_\pm(s)$ is the Gaussian quotient
of $v(\sqrt{2s}\,\cdot)$. For $h^2\le s\le1$ the union of the two scaled
positivity sets satisfies the sparsity condition of Lemma~\ref{M:lem:almost} with
$a=h/\sqrt{2s}$. Thus if both masses are positive at $h^2$, they
remain positive by \eqref{M:eq:derivative} and
\[
        s\frac{d}{ds}\log(M_+(s)M_-(s))\ge4-C_d(h^2/s)^{1/4}.
\]
The error has bounded integral against $ds/s$ on this range.
Moreover $M_\pm(1)\le C_d S_p(u)^2$, since
$\|u_1-\mathrm e u\|_2\le\mathrm e\|(1-H)u\|_2$
by the spectral theorem. Integration gives
\[
                     M_+(h^2)M_-(h^2)\le C_d h^8 S_p(u)^4 ,
\]
also valid when a mass vanishes at $h^2$.

Fix $s=h^2$ and impose the one real linear condition
$\int p_{3s/2}u_s=0$. The two sign integrals against $p_{3s/2}$
are equal. Their common value is at most
\[
     \left(\int p_{3s/2}^2/p_s\right)^{1/2}
                 \min(M_+(s),M_-(s))^{1/2}\le C_d h^2 S_p(u).
\]
The Gaussian integral is finite and independent of $s$.
Finally $u=e^{-sH}u_s$ and Dirichlet heat domination gives
$|u(x)|\le\int p_s(x-y)|u_s(y)|\,dy$. For $|x|\le2h$
one has $p_s(x-y)\le C_d p_{3s/2}(y)$ by completing the square.
This proves \eqref{M:eq:small}.
\end{proof}

\section{A radial deformation with sublinear volume cost}
\label{M:sec:radial}

The distance added to a radius will be bounded, while the relative
change of length along a sphere will decay inversely with its radius.
This lets us save a fixed amount of energy near the center per unit
of deformation, at a volume cost of order $V^{1-1/d}$.

\begin{lemma}\label{M:lem:radial}
Let $d\ge2$, let $U\subset\mathbb R^d$ be bounded open of volume $V$,
and let $p\in\mathbb R^d$, $0<h\le1$. In dimension two suppose also
that, in some choice of vertical direction, every ball of radius $h$
with center strictly higher than $p$ meets $U$ in area at most
$\delta h^2$, where $\delta>0$ is a sufficiently small absolute
constant. Put $G=U\setminus\overline B_h(p)$.
For $0<\epsilon\le1/20$ there is a bounded open set
$\widetilde G$ of volume at most
\[
                 |G|+C_d\epsilon V^{1-1/d}
\]
and a linear $L^2$-isometry from $H^1_0(G)$ into
$H^1_0(\widetilde G)$, denoted $v\mapsto\widetilde v$, such that
\begin{equation}\label{M:eq:radial-gain}
 \int_{\widetilde G}|\nabla\widetilde v|^2
 \le \int_G|\nabla v|^2
          -c_d\epsilon\int_G\frac{|v(x)|^2}{(1+|x-p|)^4}\,dx .
\end{equation}
\end{lemma}

\begin{proof}
Translate $p$ to zero and set
\[
 \rho(r)=r+\epsilon\frac{r}{1+r},\qquad
 \lambda(r)=\rho'(r)=1+\frac{\epsilon}{(1+r)^2}.
\]
Let $\widetilde G$ be the image under $r\theta\mapsto\rho(r)\theta$,
where $\theta\in\mathbb S^{d-1}$. The Jacobian is
$\lambda(r)(\rho(r)/r)^{d-1}\le1+C_d\epsilon/(1+r)$.
The bound
$\int_U(1+|x|)^{-1}\,dx\le C_d V^{1-1/d}$ follows for $V>0$
by splitting at radius $V^{1/d}$ and integrating $|x|^{-1}$
in the inner ball. This proves the volume estimate.
The empty case is immediate.

First take a smooth compact test $v$ on $G$ and extend it by zero.
Use surface measure in $\theta$ and Lebesgue measure in $r$.
Put
\[
 w(r,\theta)=r^{(d-1)/2}v(r\theta),\qquad
 \rho(r)^{(d-1)/2}\widetilde v(\rho(r)\theta)
                     =\lambda(r)^{-1/2}w(r,\theta).
\]
This preserves mass. The original energy, after one integration
by parts in $r$, is
\begin{equation}\label{M:eq:polar-energy}
 \int_0^\infty\!\!\int_{\mathbb S^{d-1}}
 \left(|w_r|^2+\frac{1}{r^2}
       \left(|\nabla_\theta w|^2+\frac{(d-1)(d-3)}4 |w|^2\right)\right)
                 \,d\theta\,dr .
\end{equation}
The transformed angular expression replaces $r^{-2}$ by $\rho^{-2}$.
For the radial expression the new integral at each $\theta$ is
\[
 \int_0^\infty\left(\lambda^{-2}|w_r|^2+
      \left(\frac{\lambda''}{2\lambda^3}
                  -\frac{5(\lambda')^2}{4\lambda^4}\right)|w|^2
              \right)\,dr ,
\]
by expanding the square and integrating the mixed term by parts.
There are no end terms since $w$ vanishes near both ends.

Write $d\sigma=dr\,d\theta$. The decrease of the radial energy
is at least
\[
 \epsilon\int\left(\frac{3|w_r|^2}{2(1+r)^2}
                         -\frac{3|w|^2}{(1+r)^4}\right)d\sigma .
\]
Indeed $1-\lambda^{-2}\ge(3/2)(\lambda-1)$ and
$\lambda''=6\epsilon(1+r)^{-4}$. Integrating the derivative
of $(1+r)^{-3}$ against $|w|^2$ and applying Cauchy--Schwarz gives
\[
      \int (1+r)^{-2}|w_r|^2\,d\sigma
            \ge \frac94\int(1+r)^{-4}|w|^2\,d\sigma .
\]
Consequently the decrease is at least
\begin{equation}\label{M:eq:radial-margin}
 \epsilon\int\left(\frac{|w_r|^2}{12(1+r)^2}
                        +\frac{3|w|^2}{16(1+r)^4}\right)d\sigma ,
\end{equation}
since $(3/2-1/12)(9/4)-3=3/16$.
For $d\ge3$ the angular energy cannot increase, proving
\eqref{M:eq:radial-gain} in these dimensions.

In dimension two fix an open arc $I$ of length $\pi/3$
centered on the upward vertical. For functions $f$ on the circle,
\begin{equation}\label{M:eq:angular-arc}
 \int_{\mathbb S^1} (|f'|^2-|f|^2/4)
   \ge c\int_{\mathbb S^1}(|f'|^2+|f|^2)-C\int_I |f|^2
\end{equation}
with absolute $c>0$ and $C<\infty$.
Indeed on functions vanishing on the arc the first Dirichlet
eigenvalue of the remaining interval is $(3/5)^2>1/4$.
Fix $0<c<((3/5)^2-1/4)/(1+(3/5)^2)$.
If no $C$ worked, normalize a violating sequence in $L^2$ with
$C$ tending to infinity. Its derivative norms stay bounded and
its mass on $I$ tends to zero. A strong $L^2$ and weak $H^1$ limit
would violate the indicated strict gap.

Put $a(r)=1/(r^2(1+r))$. Since
$r^{-2}-\rho^{-2}$ is between two positive absolute multiples of
$\epsilon a(r)$, applying \eqref{M:eq:angular-arc} at each radius
bounds the angular energy decrease below by
\begin{equation}\label{M:eq:angular-margin}
 c\epsilon\int a(r)(|w_\theta|^2+|w|^2)\,d\sigma
             -C\epsilon\int_{\theta\in I}a(r)|w|^2\,d\sigma .
\end{equation}
We control the last integral using the sparse region. Cover
$\{r\ge h,\ \theta\in I\}$ by balls $B$ of radius $h/8$
centered in that set with bounded overlap, for instance from
a maximal $h/8$-separated family. Their centers are strictly higher
than zero. On each such ball, by Cauchy--Schwarz and the scaled
embedding of $H^1$ into $L^4$ on a two-dimensional ball,
\[
   \int_B |v|^2
       \le |U\cap B|^{1/2}\|v\|_{L^4(B)}^2
       \le C\sqrt\delta\int_B (|v|^2+h^2|\nabla v|^2).
\]
The weight $a$ varies by a bounded factor on each ball. Multiply
by this weight and sum. Since $v$ vanishes for $r\le h$, we get
\[
 \begin{split}
 \int_{\theta\in I} a(r)|w|^2\,d\sigma
   &\le C\sqrt\delta\int_G a(r)(|v|^2+h^2|\nabla v|^2)\,dx\\
   &\le C'\sqrt\delta\int
      \left(a(r)(|w|^2+|w_\theta|^2)
                        +(1+r)^{-2}|w_r|^2\right)d\sigma .
 \end{split}
\]
For the last inequality use $r^{1/2}v_r=w_r-w/(2r)$,
$h^2/r^2\le1$ and $h^2 a(r)\le2(1+r)^{-2}$ when $r\ge h$,
$h\le1$. Thus for sufficiently small absolute $\delta$ the error
in \eqref{M:eq:angular-margin} is absorbed by its first term and
the radial derivative term in \eqref{M:eq:radial-margin}. This proves
\eqref{M:eq:radial-gain} also in the plane.

Finally the image of each smooth compact test is smooth and
compactly supported in $\widetilde G$. The mass identity and
energy inequality applied to differences give the extension by
density to the stated spaces.
\end{proof}

\section{Proof of the volume saving}\label{M:sec:saving}

\begin{proof}[Proof of Theorem~\ref{M:th:cut}]
Write $H=H_U$ and $\mathcal E=\mathbf1_{[0,1]}(H)L^2(U)$.
Choose a dimensional $\delta>0$ smaller than half the unit ball
volume, also small enough for Lemma~\ref{M:lem:radial} in the plane.
For each sufficiently small $h>0$ some ball $B_h(p)$ meets $U$
in volume at least $\delta h^d$. Indeed if all such balls met $U$
in less, cover space by a bounded-overlap family of them.
On each ball the squared $L^2$ norm of a zero-extended Dirichlet
function is at most $C_d h^2$ times its gradient integral there,
by Poincar\'e since at least half the ball is unoccupied.
Summation would contradict $N_U(1)\ge1$ for $h$ small in terms of $d$.

Take a highest such center $p$, with height measured in the first
coordinate. This is possible by boundedness of $U$ and continuity
of the volume of intersection in the center. Thus both
Lemmas~\ref{M:lem:gaussian} and~\ref{M:lem:radial} apply.
Use the subspace of codimension at most one supplied by
Lemma~\ref{M:lem:gaussian}. For any $u$ in this subspace put
\[
    w=(1-H)u,\quad Q(u)=\int |\nabla u|^2-\int u^2,\quad
    M(u)=\int (1+|x-p|)^{-4}u^2,\qquad S_p(u)^2=M(u)+\|w\|_2^2 .
\]
We have $Q(u)\le-\|w\|_2^2$ by the spectral theorem.

Let $G=U\setminus\overline B_h(p)$ and choose a smooth cutoff
$0\le\chi\le1$ vanishing on $B_{5h/4}(p)$, equal to one outside
$B_{2h}(p)$, with $|\nabla\chi|\le C_d/h$.
Then $v=\chi u\in H^1_0(G)$ by compact approximation.
By \eqref{M:eq:small},
\[
        \int (1-\chi^2+|\nabla\chi|^2)u^2
           \le \theta S_p(u)^2,\qquad \theta=C_d h^{d+2}.
\]
Since $S_p(u)^2\le2\|u\|_2^2$, the map to $v$ is injective
for small $h$. Furthermore
$(1-\theta)S_p(u)^2\le M(v)+\|w\|_2^2$.
Testing with $\chi^2u$ gives
\[
 \begin{aligned}
    Q(v)&=Q(u)+\langle w,(1-\chi^2)u\rangle+\int|\nabla\chi|^2u^2\\
        &\le-\tfrac12\|w\|_2^2+2\theta S_p(u)^2
         \le 4\theta M(v)
 \end{aligned}
\]
when $\theta\le1/8$. This retains control of the form even for
trials concentrated far from the cut.

Take $\epsilon=4\theta/c_d$ using the constant of
\eqref{M:eq:radial-gain}, with $h$ small enough for $\epsilon\le1/20$.
The transported space on $\widetilde G$ then has nonpositive
$Q$ and dimension at least $N_U(1)-1$. Its volume cost satisfies
\[
         |\widetilde G|\le V-\delta h^d+C_d h^{d+2} V^{1-1/d}.
\]
Set $h=c(1+V)^{-(d-1)/(2d)}$ with $c>0$ sufficiently small
depending only on $d$. All the smallness conditions hold and the
last term is at most $\delta h^d/2$. This proves the theorem.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}